\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.13in,top=1.12in,bottom=1.05in,
            headsep=17pt,headheight=14pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{16324A}
\definecolor{accent}{HTML}{00655F}
\hypersetup{pdftitle={The regularity radius of Delone sets grows linearly with dimension},
 pdfauthor={Joshua Nunley},pdfkeywords={Delone sets, regularity radius, local symmetry, subgroup chains},
 colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\BB}{\overline{B}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\UU}{\mathrm{U}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\lin}{\operatorname{lin}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@delone{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\small\color{ink}\textsc{The regularity radius of Delone sets}\hfil\thepage}
 \def\@evenhead{\small\color{ink}\thepage\hfil\textsc{Joshua Nunley}}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} The regularity radius of Delone sets\\[3pt]
grows linearly with dimension\par}
\vspace{12pt}
{\large Joshua Nunley\par}
\vspace{4pt}
{\small December 2026\par}
\end{center}
\thispagestyle{plain}
\begin{abstract}
Let $X$ be a Delone set in dimension $d$ with covering radius $R$.
If all sites have congruent pointed patches of radius $KdR$,
the symmetry group acts transitively, for an absolute $K$.
The known lower bound $2dR$ makes this order sharp. More generally,
if $X$ has at most $m$ pointed patch types at radius $KmdR$, these
types are exactly the site orbits. Any Delone set using only these
types is isometric to $X$. We control small local motions by tracking
common fixed spaces, then bound subgroup chain lengths in the
resulting finite groups. This also bounds symmetry drops in a regular
system. Given an orbit bound $m$ and a covering bound $U$, we recover
symmetry generators from one expanding window of radius $O(mdU)$.
The bound concerns spatial reach and gives no running-time guarantee.
\end{abstract}

\section{Local recognition}\label{sec:intro}

A \emph{Delone set} $X\subseteq\R^d$ has a positive lower bound on
distances between distinct sites and a finite covering radius
\[
 R=\sup_{z\in\R^d}\dist(z,X).
\]
We take $d\ge1$. Bounded regions meet $X$ in finite sets, so each
distance to $X$ is attained and the closed balls of radius $R$ about
the sites cover space. Write $G=\Sym(X)$ for the group of all Euclidean
isometries mapping $X$ onto itself, including those reversing orientation.

At a site $x$, the \emph{patch} $C_x(t)=X\cap\BB(x,t)$ is pointed at $x$.
A match from $x$ to $y$ at radius $t$ is an ambient isometry mapping $x$
to $y$ and $C_x(t)$ onto $C_y(t)$. Let $N_X(t)$ count the resulting types,
allowing infinitely many. Global symmetries preserve types at every radius.
The question is when local matches already give global symmetries.

\begin{theorem}[Linear recognition radius]\label{thm:main}
There is an absolute constant $K$ with the following property. Let $m\ge1$
be an integer and suppose
\[
             \rho\ge KmdR,\qquad N_X(\rho)=k\le m .
\]
Every $\rho$-match belongs to $G$, and $G$ has exactly $k$ site orbits.
Moreover, let $Y\subseteq\R^d$ be a Delone set. If every pointed
$\rho$-patch of $Y$ occurs up to isometry in $X$, then $Y$ is isometric to $X$.
\end{theorem}

Thus the list of types determines the whole set up to isometry.
Even a second set using only types on the list must realize all of them.
We require neither a common covering bound nor knowledge of the
frequencies of the types. The constant $K$ is independent of the
minimum spacing in $X$.

There is also a way to find the types starting at a single site.
Given bounds on the number of orbits and on the covering radius,
Theorem~\ref{thm:window} recovers the set and its symmetry group
from one expanding window.

\subsection{The scale of the bound}

Call $X$ \emph{regular} if $G$ acts transitively, and \emph{multiregular}
if it has finitely many site orbits. Write $\mathcal R_d$ for the infimum
of $s>0$ such that $N_X(sR)=1$ forces regularity for every Delone set
in $\R^d$, using each set's own covering radius. Then
\begin{equation}\label{eq:order}
                        2d\le \mathcal R_d\le Kd .
\end{equation}
The upper bound is Theorem~\ref{thm:main} with $m=1$.
The lower bound is due to Baburin et al.~\cite[\S2 and Theorems 5.8--5.9]{engel}.
For $d\ge2$ their nonregular Engel sets give one type at any prescribed
$0<\rho<2dR$, with spacing depending on $\rho$. For $d=1$ we illustrate
this directly. Given $0<\rho<2R$, take all gaps $2R$ except one in
$(\rho,2R)$. The covering radius is $R$ and all $\rho$-patches are
singletons. The exceptional gap's endpoints form an invariant pair.

Equation~\eqref{eq:order} improves on the asymptotic bounds
$O(d^2\log d)$ and $O(d\log d)$ conjectured by Dolbilin, Garber,
Schulte and Senechal~\cite[Conjectures 3.5--3.6]{bounds}.
It requires none of the spanning or reachability conditions of
their partial results. The optimal multiplier remains undetermined.

For several types, Dolbilin, Lagarias and Senechal~\cite[Theorem 1.3]{dls}
proved the orbit and uniqueness conclusions under the condition
\begin{equation}\label{eq:dls}
 k=N_X(\rho)<\frac{\rho}{CR},
 \qquad C=2(d^2+1)\log_2(2R/r+2),
\end{equation}
where the open packing balls of radius $r$ are disjoint. Their stars
encode pointed patches by the segments to all sites of the closed
patch, including the center itself. They asked whether $C$ could
depend on dimension alone
\cite[p.~481]{dls}. Taking $m=k$ in Theorem~\ref{thm:main} permits
$C=Kd$, even with equality in the threshold. We do not determine
the optimal joint dependence on $k$ and $d$.

\subsection{Why start farther out?}\label{sec:idea}

Let $S_x(t)$ be the group of ambient isometries fixing $x$ and
preserving $C_x(t)$ setwise. Increasing $t$ can split a patch type
or shrink $S_x(t)$. If neither happens anywhere in one step of
length $2R$, every match propagates across the set.
This local criterion goes back to Delone, Dolbilin, Shtogrin and
Galiulin~\cite{local} for one type. The proof for several types and the
count over representatives are central to~\cite[\S4]{dls}.
The difficulty is to bound how long the groups can keep shrinking.

The proof of~\cite[Theorem 1.3]{dls} sums $\log_2|S_x(2R)|$ over
representatives at the outer radius. Counting images of a spanning
simplex introduces $r$ via a packing estimate. Even a factorial order
bound would cost an extra logarithm in $d$ by this method.

\lead{Geometry (\S\ref{sec:geometry}).}
Start at $L=16(md+1)R$. Local motions with small rotational parts
at nearby sites commute. The key is that iterated commutators
contract while the total loss of usable patch radius stays bounded.
Their common fixed spaces shrink as we include more sites. Summing
dimensions over patch types gives a step at which all spaces stop
shrinking and adjacent sites have the same space. A nonidentity
small motion would then confine $X$ to a bounded neighborhood of
one proper affine subspace, contradicting relative density.

\lead{Finite groups (\S\ref{sec:groups}).}
At $L$ the groups are therefore separated. We bound the length of
their subgroup chains by $O(d)$, using short chains in permutation
groups even when the orders are factorial. Only the subgroup acting
by scalars on every block needs a packing estimate, on a product of
circles. We first combine the two bounds in Section~\ref{sec:proof}.

\section{From local stability to global symmetry}\label{sec:proof}

\subsection{Restriction and propagation}

Use $C_x^X(t)$ when the underlying set needs to be specified.
For a match $g$ at radius $a$ from $x\in X$ to $y\in Y$, we have
\begin{equation}\label{eq:restrict}
 g C_z^X(b)=C_{gz}^Y(b)
 \quad\text{if }z\in X,\quad b\ge0,\quad |z-x|+b\le a .
\end{equation}
Indeed $gz\in Y$ and the two smaller closed balls lie in the
respective larger balls. Intersect the larger patches with the
smaller balls and apply $g$. In particular the partitions of $X$
into types refine with radius, and the groups $S_x(t)$ decrease by
inclusion. A match within $X$ conjugates $S_z(b)$ onto $S_{gz}(b)$
under the conditions of~\eqref{eq:restrict}.

\begin{lemma}\label{lem:span}
Join distinct sites of $X$ at distance at most $2R$. This graph is
connected, and $C_x(2R)$ affinely spans $\R^d$ for each $x\in X$.
In particular $S_x(t)$ is finite for $t\ge2R$.
\end{lemma}
\begin{proof}
The segment between two sites is covered by the finitely many closed
$R$-balls about sites that meet it. Their nonempty traces on the
segment have connected intersection graph, since otherwise the segment
would split into two disjoint nonempty closed sets. Intersecting balls
have centers at distance at most $2R$.

For the span assertion, see also~\cite[Lemma 3.1]{bounds}. Suppose
$C_x(2R)$ lies in a hyperplane through $x$ with unit normal $v$.
Local finiteness gives $\eta>0$ with $C_x(2R+\eta)=C_x(2R)$.
An $R$-ball centered at $x+(R+\eta)v$ misses the hyperplane but
contains a site. This contradicts the patch equality. Finally the
action on $C_x(t)$ is faithful when the patch spans, since an affine
map is determined by its values on an affine basis.
\end{proof}

Write $\mathcal P_t$ for the partition into $t$-types.
Call a step from $t$ to $t+2U$ \emph{stable} if
\begin{equation}\label{eq:stable}
 \mathcal P_t=\mathcal P_{t+2U}
 \quad\text{and}\quad
 S_x(t)=S_x(t+2U)\quad (x\in X).
\end{equation}
Here $U\ge R$ allows for a supplied upper bound on the covering
radius. We will use $U=R$ until the reconstruction problem.
We give the propagation argument of~\cite[\S4]{dls} in the form
needed below. See also~\cite[Theorem 5 and \S3]{crystal} and
\cite[Theorem 2.1]{bounds}.

\begin{lemma}[Propagation]\label{lem:propagate}
Suppose \eqref{eq:stable} holds with $t\ge 2U$. Every $t$-match
within $X$ is a symmetry of $X$. If $\rho\ge t+2U$ and every
$\rho$-patch of a Delone set $Y$ occurs in $X$, then each $t$-match
from $X$ to $Y$ carries $X$ onto $Y$.
\end{lemma}

\begin{proof}
First consider a $t$-match $g$ within $X$, from $x$ to $y$.
The partition equality supplies a $(t+2U)$-match $h$ between the
same sites. Then
\[
              h^{-1}g\in S_x(t)=S_x(t+2U),
\]
so $g$ itself matches at the larger radius.

The same enlargement works for a $t$-match $g$ from $x\in X$ to
$y\in Y$. Choose a $\rho$-match $u$ from $y$ back to some site of
$X$. The composition $ug$ is a $t$-match within $X$, hence matches
there at $t+2U$. Composing with $u^{-1}$ at this radius proves the
assertion for $g$.

Now use either target set, writing it as $Y$. For every neighbor
$z$ of $x$, restriction~\eqref{eq:restrict} gives a $t$-match by the
same $g$ from $z$ to $gz$. Along paths in Lemma~\ref{lem:span} this
gives $gX\subseteq Y$ and a $t$-match at every site of $X$.
Each $y'\in Y$ lies within $R$ of some $gx'$ with $x'\in X$,
since $gX$ has covering radius $R$. The match at $x'$ includes $y'$
in its image, as $R\le t$. Thus $gX=Y$.
\end{proof}

\subsection{Two estimates}

For a finite group $F$ write $\ell(F)$ for the largest number of
strict inclusions in a chain of subgroups of $F$. The use of chain
length in the local criterion is due to the tower bound
of Dolbilin and collaborators~\cite[Theorem 3.6 and following remark
in the preprint]{tower}. Their tower height counts groups, giving
$\ell(F)+1$. For $F=S_x(2R)$ the resulting one-type criterion
uses radius $2(\ell(F)+2)R$. We will bound the length at a later radius.

All operator norms below are induced by Euclidean norms. For an
isometry $g$, let $\lin(g)$ denote its orthogonal linear part.
An isometry fixing $x$ is determined by this part, since it acts
as $z\mapsto x+\lin(g)(z-x)$.

\begin{proposition}[Separation]\label{prop:separation}
Put $J=md$ and $L=16(J+1)R$. If $N_X(H)\le m$ for some
$H\ge L+2JR$, then for every $x\in X$,
\[
       g\in S_x(L),\quad \|\lin(g)-I\|\le 1/8
       \quad\Longrightarrow\quad g=\id .
\]
\end{proposition}

\begin{proposition}[Chain length]\label{prop:length}
There is an absolute integer $B\ge1$ such that every finite
$F\le\OO(d)$ with $\|A-I\|>1/8$ for all $A\in F\setminus\{I\}$
satisfies $\ell(F)\le Bd$.
\end{proposition}

\subsection{Counting the changes}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the propositions]
With $B$ as in Proposition~\ref{prop:length}, take
\[
       K=34+2B,\qquad q=mBd+m,\qquad H=L+2qR .
\]
Since $q\ge md$ and $H/R=(16+2B)md+16+2m\le Kmd$,
we have $L+2mdR\le H\le\rho$. By restriction, $N_X(H)=p\le k$.
Fix representatives $x_1,\ldots,x_p$ of the $H$-types.

Consider the $q$ steps between radii
\[
                      t_i=L+2iR,\qquad 0\le i\le q .
\]
There are at most $p-1$ steps in which $\mathcal P_{t_i}$ changes,
since any proper refinement increases the number of classes.
At each representative the group $S_{x_a}(L)$ is finite by
Lemma~\ref{lem:span} and its linear parts form an isomorphic subgroup
of $\OO(d)$. By the two propositions the chain at $x_a$ has at most
$Bd$ strict inclusions. An $H$-match taking $x_a$ to $x$ conjugates
the whole chain to the chain at $x$. Thus every strict inclusion at
any site is detected at a representative, at that same step.

The number of steps failing~\eqref{eq:stable} is at most
\[
                   p-1+pBd\le q-1 .
\]
Take a stable step starting at $t$. Every $\rho$-match within $X$
restricts to a $t$-match and hence belongs to $G$ by
Lemma~\ref{lem:propagate}. The $\rho$-types are therefore the orbits.
If $Y$ is as in the theorem, choose any site of $Y$ and invert a
$\rho$-match to $X$ there. Restricting the inverse to radius $t$
and applying the same lemma proves the assertion for $Y$.
\end{proof}

\subsection{Drops in a regular system}

For regular $X$ set
\[
 D(X)=\#\{i\ge1:S_x(2iR)\supsetneq S_x(2(i+1)R)\}.
\]
Transitivity makes this independent of $x$. Dolbilin et al.\
\cite[Problem 5.4]{bounds} ask for the maximal drop $D_d$ over
regular systems in dimension $d$, or bounds on it.

\begin{corollary}\label{cor:drop}
For $d\ge2$,
\[
                      d-2\le D_d\le 8(d+1)-1+Bd .
\]
The upper bound holds also for $d=1$.
\end{corollary}
\begin{proof}
The lower bound is the regular Engel example recorded
in~\cite[Problem 5.4]{bounds}. To see the parameters, use
\cite[Proposition 3.1 and Theorems 5.5--5.6]{engel} with a sequence
of period $d-1$, horizontal mesh $2a$, layer spacing $2b$ and
shift $0<\tau<a$.
Since $R^2=b^2+(d-1)a^2$, choosing $a/b$ sufficiently small ensures
$iR<(i+1)b$ for $1\le i\le d-1$. In this range $S_x(2iR)$ has
order $2^{d-i-1}(d-i-1)!$, decreasing strictly to $1$.

For the upper bound use $m=1$ in Proposition~\ref{prop:separation},
which applies at every sufficiently large $H$ by regularity.
The grid reaches $L=16(d+1)R$ at index $8(d+1)$, after $8(d+1)-1$
steps. From there on every finite segment of the descending chain
has at most $Bd$ drops by Proposition~\ref{prop:length}.
\end{proof}

The bound counts the losses realized at the indicated radii. It
does not estimate the order or the full subgroup lattice of $S_x(2R)$.

\section{Separation of the local groups}\label{sec:geometry}

Write $\delta=1/8$. Call a Euclidean isometry $f$ \emph{small} if
$\|\lin(f)-I\|\le\delta$. Smallness is unchanged by conjugation
by Euclidean isometries. It places no bound on the translation
part without information on a fixed point.

\subsection{Commutation on a finite patch}

The classical device of forming successively smaller commutators
has geometric precedents in the study of motions with small rotational
parts, for example~\cite[\S\S2.4, 3]{bk}. Here the difficulty is that
two motions come with different centers and act on $X$ only locally.
We keep track of how much of the original patch remains available.

\begin{lemma}\label{lem:commute}
Let $J\ge1$, $L=16(J+1)R$ and $x,y\in X$ with $|x-y|\le4JR$.
If $g\in S_x(L)$ and $h\in S_y(L)$ are small, then $gh=hg$
as ambient isometries.
\end{lemma}

\begin{proof}
Translate $x$ to $0$ and write a motion as $(A,a)\colon z\mapsto Az+a$.
Set $g=(A,0)$ and define
\[
        h_0=h,\qquad h_i=(B_i,b_i),\qquad
        h_{i+1}=g h_i g^{-1}h_i^{-1}.
\]
Since $h$ fixes $y$, we have $b_0=(I-B_0)y$, so $|b_0|\le JR/2$.
We show first that some $h_i$ is the identity, then descend to $h_1$.

\lead{Contraction.}
The multiplication rule for affine maps gives
\[
 B_{i+1}=AB_iA^{-1}B_i^{-1},\qquad b_{i+1}=(A-B_{i+1})b_i .
\]
Right multiplication by an orthogonal matrix preserves the operator
norm. Thus
\begin{align*}
 \|B_{i+1}-I\|
 &=\|AB_i-B_iA\|\\
 &=\|(A-I)(B_i-I)-(B_i-I)(A-I)\|\\
 &\le 2\delta\|B_i-I\|=\tfrac14\|B_i-I\|.
\end{align*}
In particular $\|B_i-I\|\le\delta$ for all $i$, and
\[
 |b_{i+1}|\le(\delta+2\delta^2)|b_i|\le\tfrac14 |b_i|.
\]

\lead{Validity of both words.}
Say $f$ is valid to radius $s$ if $f$ and $f^{-1}$ carry every
point of $C_0(s)$ into $X$. Images may leave the ball.
The map $h_0$ is valid to $s_0=L-4JR$ because $C_0(s_0)\subseteq C_y(L)$.
Put $s_{i+1}=s_i-2|b_i|$. For every $i$ we have
\begin{equation}\label{eq:reserve}
 s_i\ge L-4JR-2\sum_{j\ge0}4^{-j}|b_0|
     \ge L-4JR-\tfrac43 JR>2R .
\end{equation}
Suppose $h_i$ is valid to radius $s_i$. Consider the two words
\[
             g h_i g^{-1}h_i^{-1},\qquad h_i g h_i^{-1}g^{-1}.
\]
Starting at a site of norm at most $s_{i+1}$, apply either word
from right to left. Each occurrence of $h_i$ or $h_i^{-1}$ can
increase the norm by at most $|b_i|$, and $g^{\pm1}$ preserve
norm. There are only two such increases. Every input is therefore
within radius $s_i\le L$ and, by induction through the word, is a
site. This proves validity of $h_{i+1}$ to radius $s_{i+1}$.

Consequently $h_i$ maps $C_0(2R)$ into $X$ and moves each of its
points by at most $2R\|B_i-I\|+|b_i|$. Eventually this is smaller
than the distance between any two distinct sites. Then $h_i$ fixes the
patch pointwise and is the identity by Lemma~\ref{lem:span}.
The number of iterations can depend on the spacing. The radius
in~\eqref{eq:reserve} does not.

\lead{Descent by finite order.}
Suppose $D=h_{i+1}=[g,h_i]$ commutes with $g$, using
$[a,b]=aba^{-1}b^{-1}$. We claim $D=\id$. Indeed
\[
        [g^{n+1},h_i]=g[g^n,h_i]g^{-1}D
        \quad\Longrightarrow\quad [g^n,h_i]=D^n\quad(n\ge0)
\]
by induction. The original $g$ has finite order $N\ge1$ by
Lemma~\ref{lem:span}, so $D^N=\id$. Moreover, for every $n\ge0$,
\[
 \|\lin(D^n)-I\|
  =\|A^n(B_i-I)-(B_i-I)A^n\|\le 2\delta=\tfrac14 .
\]
These identities hold in the ambient isometry group. We need no
patch validity for these powers.

For any $w\in\R^d$ put $v=Dw-w$. The successive displacements
of $w$ under $D$ are all within $|v|/4$ of $v$, yet their sum is
\[
     \sum_{n=0}^{N-1}\lin(D^n)v
     =\sum_{n=0}^{N-1}(D^{n+1}w-D^nw)=0 .
\]
Subtracting this sum from $Nv$ gives $N|v|\le N|v|/4$. Hence $v=0$
for every $w$, proving the claim. Thus $h_i$ commutes with $g$.
Starting with the identity iterate and descending gives $gh=hg$.
\end{proof}

\subsection{A common fixed space across types}

\begin{proof}[Proof of Proposition~\ref{prop:separation}]
Now $J=md$. At each site $x$ let
\begin{equation}\label{eq:fixed}
 F_j(x)=
 \bigcap_{z\in C_x(2jR)}
 \ \bigcap_{\substack{f\in S_z(L)\\ f\ \mathrm{small}}}
                \Fix(f),\qquad 0\le j\le J .
\end{equation}
Here $\Fix(f)$ is the fixed set in the whole ambient space.
These are nested decreasing \emph{nonempty} affine spaces.
Indeed any two centers $z$ in the outer intersection are at
distance at most $4JR$, so all the indicated motions commute by
Lemma~\ref{lem:commute}. There are finitely many motions, each
of finite order by Lemma~\ref{lem:span}. They generate a finite
group, since one can reorder any word and reduce each exponent
modulo its order. The average of any orbit is a common fixed point.

If $u$ matches the $H$-patch at $x$ to that at $x'$, then
\begin{equation}\label{eq:equivariance}
                        u F_j(x)=F_j(x')\quad(0\le j\le J).
\end{equation}
In fact $2jR+L\le H$, so~\eqref{eq:restrict} transports all centers
and their full $L$-patches. Conjugation by $u$ preserves smallness
and transports the fixed sets.

Suppose there is a nonidentity small motion at some site $x$ in
$S_x(L)$. Then $F_0(x)$ is proper. Fix representatives
$x_1,\ldots,x_p$ of the $H$-types, $p\le m$. By~\eqref{eq:equivariance}
one representative also has a proper initial space. Consequently
\[
                \sum_{a=1}^p \dim F_0(x_a)\le pd-1<J .
\]
The sum of the dimensions is a nonnegative integer. Over $J$ steps
there is an index $j<J$ at which it is unchanged. Each summand is
nonincreasing, so all are unchanged at that index. Nested nonempty
affine spaces of the same dimension coincide. Transporting from
our representatives gives
\[
                       F_{j+1}(x)=F_j(x)\quad\text{for all }x\in X .
\]

This single index works even for neighbors of different types.
If $|x-y|\le2R$, then $C_y(2jR)\subseteq C_x(2(j+1)R)$ and hence
\[
                  F_j(x)=F_{j+1}(x)\subseteq F_j(y).
\]
Exchange $x$ and $y$ and use connectivity to get one common
affine space $F$ for all sites. It is proper by the original
choice of a small motion. By~\eqref{eq:equivariance} every
$H$-match preserves $F$, so the distances of sites to $F$ take
at most $p$ values. If their maximum is $M$, the covering property
puts every point of $\R^d$ within $M+R$ of $F$. A line normal to
$F$ contradicts this bound.
\end{proof}

\section{Short chains in separated finite groups}\label{sec:groups}

We prove Proposition~\ref{prop:length} over $\C$. Real orthogonal
groups embed in unitary groups of the same degree. The operator
norm of a real matrix $T$ is unchanged, since
$|T(u+iv)|^2=|Tu|^2+|Tv|^2$ for real $u,v$ and one can test on
real vectors. We use natural logarithms unless the base is indicated.

\subsection{Chain lengths and structural inputs}

For finite groups we use
\begin{equation}\label{eq:extension}
 \ell(F)\le\log_2|F|,\qquad
 \ell(F)\le\ell(D)+\ell(F/D)\quad(D\triangleleft F).
\end{equation}
Each strict step costs an index of at least two. For the second
inequality, at a strict step $F_1>F_2$ either the images in $F/D$
or the intersections with $D$ decrease strictly, by the order
formula $|F_i|=|F_iD/D|\,|F_i\cap D|$. Delete repeats in both
chains. In fact equality holds in the second bound
\cite[Lemma 2.1]{cst}. Length is monotone for subgroups, so a
subgroup of a direct product has length at most the sum of the
lengths of the factors.

Here are the finite group results used in the argument. We state
the required forms to specify the dependence on the dimension.
A finite $P\le\UU(b)$ is \emph{primitive} if it permutes no direct
sum decomposition of $\C^b$ into more than one nonzero subspace.
Write $Z(P)$ in this section for the scalar subgroup of a primitive
$P$.

\begin{itemize}
\item Cameron, Solomon and Turull~\cite[Theorem 1]{cst} give in
particular $\ell(\mathfrak S_n)\le2n$ for the symmetric group.
These chains have no normality requirement.
\item Jordan's theorem with Collins's bound~\cite{collins} gives
an abelian normal subgroup of index at most $j(r)$ in every finite
subgroup of $\GL_r(\C)$, with $j(r)=(r+1)!$ sufficient for $r\ge71$.
Thus $\log j(r)=O(r\log(r+1))$ on all positive degrees.
\item By Green~\cite[Proposition 4.2]{green}, if $b$ is sufficiently
large, $P$ is primitive and
\[
                  [P:Z(P)]\ge\exp(b/\log b),
\]
then $P$ contains a normal subgroup isomorphic to the alternating
group $\mathfrak A_n$ with $n\ge cb/(\log b)^4$ for an absolute
$c>0$. For $n\ge15$ we use
$\Aut(\mathfrak A_n)\simeq\mathfrak S_n$
\cite[Proposition A.6]{green}.
\end{itemize}

We use the corrected preprint of Green. Sah, Sawhney and Zhao
\cite[Theorem 5.2]{ssz} make explicit a further conclusion of his
argument. A subgroup of index at most two is the direct product of
the alternating factor with a commuting group. We give the
centralizer calculation below.
These structural inputs use the classification of finite simple groups.

\subsection{The primitive quotient}

\begin{lemma}\label{lem:primitive}
For an absolute constant $C_0$, every finite primitive
$P\le\UU(b)$ satisfies $\ell(P/Z(P))\le C_0 b$.
\end{lemma}

\begin{proof}
Put $Z=Z(P)$. Primitivity implies irreducibility, by taking the
orthogonal complement of an invariant subspace. More generally, the
restriction to any normal subgroup $N$ is a sum of copies of a single
irreducible representation. Indeed, complete reducibility gives the
direct sum of the isotypic components, each the sum of all copies of
a given irreducible type. Conjugation by $P$ permutes these components,
so there is only one. This argument is also in~\cite[Lemma 5.1]{green}.
In particular every abelian normal subgroup acts by scalars and $Z$ is
the center of $P$.

For any fixed finite range of $b$, Jordan's theorem bounds $[P:Z]$
uniformly. For large $b$, if $[P:Z]\le\exp(b/\log b)$, the first
bound in~\eqref{eq:extension} suffices. In the remaining case choose
$N\simeq\mathfrak A_n$ as in Green's theorem, increasing the degree
cutoff to ensure $n>15$.

\lead{Bounding the multiplicity.}
Let the restriction to $N$ consist of $r$ copies of an irreducible
module of dimension $a$, so $ar=b$. A single copy is faithful because
its kernel equals the kernel on the entire space. Disjoint triples
give an elementary abelian subgroup of order $3^{\lfloor n/3\rfloor}$
generated by disjoint $3$-cycles. Its matrices on one copy can be
simultaneously diagonalized, with cube roots of unity on the diagonal.
Faithfulness gives $3^{\lfloor n/3\rfloor}\le3^a$. Consequently
\begin{equation}\label{eq:mult}
          n\le3a+2\le3b+2,\qquad
          r\le\frac{3b}{n-2}=O((\log b)^4).
\end{equation}

\lead{The centralizer.}
Let $D=C_P(N)$, a normal subgroup containing $Z$. Schur's lemma
identifies every operator commuting with $N$ with an $r$-by-$r$
matrix of scalar maps between the chosen copies. This embeds $D$
in $\GL_r(\C)$. Conjugation on $N$ has kernel $D$ and image containing
$\Inn(N)$, which has index two in $\Aut(N)$. The preimage of $\Inn(N)$
is $ND$, so
\[
                   [P:ND]\le2,\qquad \ell(P/D)\le 2n .
\]

Take $A\triangleleft D$ abelian with $[D:A]\le j(r)$. We need a
subgroup normal in $P$. Since $N$ centralizes $D$, the normalizer of
$A$ in $P$ contains $ND$. Thus $A$ has at most two $P$-conjugates.
Their intersection $W$ is abelian and normal in $P$, so $W\le Z$.
Each conjugate has index $[D:A]$ in $D$, and a coset of $W$ in $D$
is determined by its cosets modulo all the conjugates. Hence
\[
                       [D:Z]\le[D:W]\le j(r)^2 .
\]
Use~\eqref{eq:extension} with $D/Z\triangleleft P/Z$ to obtain
\[
                 \ell(P/Z)\le 2n+2\log_2 j(r)=O(b),
\]
since~\eqref{eq:mult} gives $r\log(r+1)=o(b)$ as $b\to\infty$.
All cutoffs and constants are absolute.
\end{proof}

\lead{An earlier structural result.}
The estimate in Lemma~\ref{lem:primitive} also follows readily from
the structure announced by Weisfeiler~\cite[Theorem 2]{weisfeiler}
and the symmetric group bound. In degree $b$, that result gives a
normal abelian subgroup $A$, a normal product $T$ of alternating
groups of degrees $n_i\ge8$ with $\prod_i(n_i-1)\le b$, and a map
to $\mathfrak S_b$ with kernel $M\supseteq AT$. For primitive $P$
it gives $\log[M:AT]=O((\log b)^2)$ as $b\to\infty$. Here
$A\le Z(P)$ and $\sum_i n_i=O(b)$, since the product of the integers
$n_i-1\ge7$ dominates their sum. In $P/A$ the successive factors
$AT/A$, $M/AT$ and $P/M$ have lengths bounded by $2\sum_i n_i$,
$O((\log b)^2)$ and $2b$, respectively. This bounds $\ell(P/Z(P))$
as well. The proof above avoids relying on the announcement.

\subsection{From primitive actions to the full group}

\begin{proof}[Proof of Proposition~\ref{prop:length}]
Let $F\le\UU(d)$ be finite and separated as in the proposition.
Decompose $\C^d$ into irreducible $F$-modules. Inside each module
choose a direct sum decomposition into the largest possible number of
nonzero blocks permuted by $F$, allowing a single block. Such a
maximum exists since the number is bounded by the dimension.
The action on the blocks of this module is transitive, as the sum over
any orbit is invariant.

For a block $V$ let $P_V$ be the image on $V$ of its \emph{setwise}
stabilizer in $F$. The induced Hermitian structure makes this image
unitary. It is primitive. Indeed, a nontrivial decomposition of $V$
permuted by $P_V$ transports to every translate $fV$ as a family of
subspaces independent of the choice of $f$. Two choices differ on
the right by a setwise stabilizer. Transport thus produces a finer
decomposition permuted by $F$, contradicting maximality.
This is the usual block reduction, as in~\cite[\S2]{green}.

There are $h\le d$ blocks in all. Let $F_0$ be the kernel of the
action on this set of blocks, so $\ell(F/F_0)\le 2h$. Restricting to
the blocks and then taking scalar quotients gives a homomorphism
\[
              F_0\longrightarrow\prod_V P_V/Z(P_V) .
\]
Its image has length at most $C_0\sum_V\dim V=C_0d$ by
Lemma~\ref{lem:primitive}. We need no primitivity of the restriction
images of $F_0$ itself.

The kernel $E$ consists of elements acting by a scalar of modulus
one on each block. Divide the unit circle into $64$ half-open arcs
of equal length and record the arc on each block. Suppose $f,f'\in E$
have identical records. Every eigenvalue of $f^{-1}f'$ is then
at distance at most $2\pi/64<1/8$ from $1$. Since $f^{-1}f'$ is
unitary, its operator distance from $I$ is the maximum of these
distances. This uses the spectral theorem even if the selected blocks
are not mutually orthogonal. The quotient belongs to $F$, so
separation forces $f=f'$. We have proved
\[
                         |E|\le64^h,\qquad \ell(E)\le6h .
\]
Only the joint action was used for this estimate. Individual
projections need not be separated. Two applications
of~\eqref{eq:extension} now give
\[
                        \ell(F)\le2h+C_0d+6h\le(C_0+8)d .
\]
Any integer $B\ge C_0+8$ works.
\end{proof}

\section{Reconstruction from one expanding window}\label{sec:window}

Theorem~\ref{thm:main} concerns the types seen throughout a set.
Suppose instead that we can observe the sites in a ball about a
single chosen site $o$, and can enlarge the ball without changing
its center. What can we recover if we know a bound on the number
of site orbits?

There is a substantial literature on determining periodic sets
from local data. Anosova and Kurlin~\cite{ak} introduced an isometry
classification using collections of local clusters. Anosova,
Widdowson and Kurlin~\cite[Definition 3.5 and Lemma 3.6(c)]{awk}
use stability of the partition and local groups over a bridge length.
They allow a starting radius at least twice the covering radius and
sum logarithmic order losses over an asymmetric unit. Their
Theorem 3.10 compares complete isosets at a common stable radius,
and their Theorem 5.3 computes an isoset from a unit cell with a
motif. Here the input provides no unit cell, motif or catalogue.
We first locate a ball guaranteed to contain representatives, then
obtain the neighboring patches needed to generate the group.

\begin{theorem}[One expanding window]\label{thm:window}
Let $o\in X$ and suppose we are given $U\ge R$ and an integer
$m\ge1$ such that $G=\Sym(X)$ has at most $m$ orbits on $X$.
A query at $w$ returns the exact set $C_o(w)$ in common coordinates.
Using real field operations and order tests, an adaptive algorithm
returns one site per orbit and finitely many isometries generating
$G$. Its largest query radius satisfies
\begin{equation}\label{eq:reach}
          w_{\max}\le 2mU+16(md+1)U+2U(mBd+m)
                    \le (36+2B)mdU .
\end{equation}
The algorithm need not know $B$.
\end{theorem}

\begin{proof}
Use the connected graph on $X$ with edges of length at most $2U$
between distinct sites. It contains the graph of Lemma~\ref{lem:span}.

\lead{Locating representatives.}
The quotient graph on $G$-orbits is connected with at most $m$
vertices. Each orbit can therefore be reached from the orbit of $o$
by a path of length at most $m-1$. Lift such a path starting at $o$.
For each quotient edge take an edge witnessing it and use a symmetry
to take the source to the current site. The transported endpoint
lies in the required next orbit. Thus
\[
                          P=C_o(2(m-1)U)
\]
meets every orbit. The algorithm can form $P$ without knowing any
of the symmetries in this existence argument.

\lead{Exact matches.}
Every patch of radius $t\ge2U$ spans by Lemma~\ref{lem:span}.
To match patches centered at $x$ and $y$, choose a matrix $M$ whose
columns are $d$ independent patch differences from $x$. Enumerate
the matrices $V$ whose columns are ordered $d$-tuples of target
differences from $y$. For each, test $A=VM^{-1}$ for orthogonality
and the map $z\mapsto y+A(z-x)$ for equality of the patch image
with the target. The retained maps are all the matches, since every
match must act this way on the chosen basis. Using the same patch
twice gives its entire stabilizer. Membership in balls can be
tested with squared distances. All these operations are exact, also
over the real algebraic numbers when the data are algebraic.

\lead{Stopping.}
For $t=2U,4U,6U,\ldots$, enlarge the observation to radius
\[
                            w(t)=2mU+t+2U .
\]
Stop when the partitions of $P$ by $t$- and $(t+2U)$-matches
agree and $S_x(t)=S_x(t+2U)$ for every $x\in P$.
Compare groups as sets of ambient maps at the same site. The query
supplies both patches at each site in $P$ and at all its neighbors,
as shown in Figure~\ref{fig:window}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(394,63)
\small
\put(10,29){\color{ink}\linethickness{1pt}\line(1,0){124}}
\put(134,29){\color{accent}\linethickness{1pt}\line(1,0){76}}
\put(210,29){\color{ink}\linethickness{1pt}\line(1,0){174}}
\put(10,29){\circle*{4}}
\put(134,29){\circle*{4}}
\put(210,29){\circle*{4}}
\put(384,29){\circle*{4}}
\put(10,15){\makebox(0,0){$o$}}
\put(134,15){\makebox(0,0){$p$}}
\put(210,15){\makebox(0,0){$z$}}
\put(384,15){\makebox(0,0){$v$}}
\put(72,43){\makebox(0,0){$2(m-1)U$}}
\put(172,43){\makebox(0,0){$2U$}}
\put(297,43){\makebox(0,0){$t+2U$}}
\end{picture}
\caption{One query contains the neighbor patches. For $p\in P$,
a neighbor $z$ of $p$ and any $v\in C_z(t+2U)$, the labels bound
the three successive distances. Their sum bounds $|v-o|$ in any
dimension. For $m=1$ the first distance is zero.}
\label{fig:window}
\end{figure}

To prove the stopping rule, take any two sites in $X$. Transport
them separately to sites of $P$ by global symmetries. Matching at
either radius is unchanged by these transports, so equality of the
two partitions on $P$ implies equality on all of $X$. Stabilizer
equality transfers by conjugation. Hence~\eqref{eq:stable} holds
and Lemma~\ref{lem:propagate} applies. The observed classes are
exactly the intersections of the site orbits with $P$, and every
computed $t$-stabilizer is the full global site stabilizer.

\lead{Generators.}
We use the standard construction for a group acting on a connected
graph, combining stabilizers with maps along edges.
Choose representatives $p_1=o,p_2,\ldots,p_s$ in $P$. Include every
element of each $S_{p_i}(t)$ in the list. For every neighbor $z$ of
each $p_i$, match the $t$-patch at $z$ to the representatives and
include one match $h_{i,z}$ from the appropriate $p_j$ to $z$.
All listed maps lie in $G$.

Let $\Gamma$ be the group they generate. Every site belongs to
$\bigcup_i\Gamma p_i$. Indeed, start at $o$, and suppose a path
has reached $\gamma p_i$ with $\gamma\in\Gamma$. Its next site is
$\gamma z$ for a neighbor $z$ of $p_i$, hence is
$\gamma h_{i,z}p_j$. This proves the claim by connectivity.
For any $a\in G$ we can now write $ao=\gamma p_i$. Since
$\Gamma\le G$ and the representatives are distinct modulo $G$,
we must have $p_i=o$. Then $\gamma^{-1}a$ fixes $o$ and is in our
list. This proves $\Gamma=G$. The stabilizer matters even for
$X=\mathbb Z$, where choosing translations for all the edge maps
would miss reflections.

\newpage
\lead{Termination.}
The orbit bound implies $N_X(H)\le m$ for every $H$. Thus
Proposition~\ref{prop:separation} applies at $L=16(md+1)R$.
The algorithm's grid contains $L_U=16(md+1)U$, and
$S_x(L_U)\le S_x(L)$, even for a loose covering bound.
From $L_U$ onward every true orbit representative accounts for
at most $Bd$ strict drops by Proposition~\ref{prop:length}.
Conjugation covers all other sites, and there are at most $m-1$
partition changes. Among the next $q=mBd+m$ steps one is stable.
The first successful test therefore starts no later than
$L_U+2(q-1)U$. Including the extra radius for the neighbors gives
\[
 \begin{aligned}
 w_{\max}&\le 2mU+L_U+2qU\\
         &=\bigl((16+2B)md+4m+16\bigr)U
          \le(36+2B)mdU .
 \end{aligned}
\]
This proves~\eqref{eq:reach} without using a numerical value of
$B$ in the stopping rule.
\end{proof}

\lead{A prescribed window.}
An explicit larger radius is available without a numerical value of
$B$. For any separated group in Proposition~\ref{prop:length}, open
operator norm balls of radius $1/16$ centered at its matrices are
disjoint and lie in the ball about zero of radius $17/16$.
Comparing volumes in the $d^2$-dimensional real matrix space bounds
the order by $17^{d^2}$. Hence the chain length is at most
$d^2\log_2 17<5d^2$. The same proof permits a single query of radius
\[
                    2mU+16(md+1)U+2U(5md^2+m).
\]

\lead{Scope of recovery.}
With fixed choices in the procedure, any completion satisfying the
promises and agreeing on the successful window yields the same output.
The output specifies $X$ as $\bigcup_i\Gamma p_i$. The test cannot
certify the promises. For example, a window in $\mathbb Z$ can hide a
single extra half-integer far away. The covering bound $1/2$ still
works, but the modified set has infinitely many orbits, since its
unique site with two neighbors at distance $1/2$ must be fixed.
Nor does failure to stop in a smaller supplied window prove ambiguity.
The bounds control observation radii. They impose no bound on the
number of observed sites in terms of $m$ and $d$ alone and give no
bit complexity or robustness guarantee.

\section*{Proof and authorship notes}
\lead{Formal scope.}
\href{https://github.com/joshnunley/delone-regularity-radius/tree/v1.0.0}{The Lean companion} proves separation (Proposition~\ref{prop:separation}).
It derives the chain bound (Proposition~\ref{prop:length}), hence
recognition (Theorem~\ref{thm:main}) and the upper drop bound
(Corollary~\ref{cor:drop}),
from $\ell(\mathfrak S_n)\le 2n$ and the representation data of
\S\ref{sec:groups}. The written argument supplies the block action
and projective maps, the scalar property, the primitive group
alternatives (including Jordan bounds and the character and centralizer
data in the alternating case), and the spectral identity on the joint
kernel. Given the chain bound, Lean proves that the first successful
test meets~\eqref{eq:reach} and recovers one site per orbit and
generators of the full symmetry group. Recovery from the larger
prescribed window is proved in Lean without either group hypothesis.
Lean also proves that the finite search over basis images with Gram
and patch image tests finds exactly the matches. The reduction to real
field operations and order tests is proved on paper.
There is no verified executable.
No result depends on an exhaustive computation or a numerical certificate.

\lead{Use of AI.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to developing the mathematical arguments, searching and
checking the literature, drafting the manuscript and checking the proofs.
These model-based checks are distinct from human review.

\end{document}